\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[margin=1.32in,letterpaper]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Quantitative PPT Obstruction for Binary Linear Systems},pdfauthor={Junkai Wang and Yizhuo Zhou}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\F}{\mathbb F_2}

\newcommand{\E}{\mathcal E}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\omega_{\mathrm{PPT}}}
\newcommand{\QC}{\omega_{\mathrm{qc}}}
\newcommand{\TT}{\omega^*}
\newcommand{\cl}{\omega_{\mathrm c}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\allowdisplaybreaks
\title[A quantitative PPT obstruction]{A Quantitative PPT Obstruction for Binary Linear Systems}
\author{Junkai Wang}
\address[Junkai Wang]{Tsinghua University, Haidian District, Beijing 100084, China}
\author{Yizhuo Zhou}
\address[Yizhuo Zhou]{Department of Physics and Astronomy, University of California, Riverside, CA 92507, USA}
\date{}
\begin{document}
\begin{abstract}
A binary parity contradiction forces a loss independent of dimension for strategies whose shared state has positive partial transpose. If the contradiction contains $L$ variable occurrences, uniform testing of those occurrences gives loss at least $1/(L^2(L+1)^2)$, even for arbitrary local POVMs. The proof uses positivity twice, once in the original state and once in its partial transpose, to reverse a suffix of a word of reflections in a state-dependent seminorm. Recording the cost of each occurrence gives a weighted bound and an explicit choice of sampling law. On a twelve-equation subsystem the resulting uniform loss is at least $1/80208$, although a four-dimensional strategy satisfies every test. Reweighting a fixed system of Wang and Zhou then gives a single full-support distribution for which $\omega_{\mathrm{PPT}}+0.00001236<\omega^*<\omega_{\mathrm{qc}}=1$. The general uniform bound and this quantitative separation have been verified in Lean.
\end{abstract}
\maketitle

\section{Introduction}
A classical inconsistency in a binary linear system can be witnessed by a single addition of rows. Each variable cancels and the right hand sides sum to one. In an operator solution the analogous multiplication leaves a word of reflections. Each letter occurs an even number of times, but equal letters may be separated by operators with which they do not commute. How much of the classical cancellation survives when the shared state has positive partial transpose (PPT)?

Our answer is quantitative. A near-perfect strategy supplies two estimates for the same word, with opposite orders on one side. Their difference permits the reversal of a terminal segment. Successive reversals suffice to cancel the word. The argument uses only the rows in the contradiction, even when these rows form a small part of the system.

\subsection{Main results}
Let $B$ consist of equations $\sum_{j\in S_i}x_j=b_i$ over $\F$, with $S_i$ nonempty. A test samples an incidence $(i,j)$, sends $i$ to Alice and $j$ to Bob, and checks that Alice returns a satisfying assignment for row $i$ whose $j$th bit agrees with Bob's answer. The players cannot communicate. Write $\PP(B,\mu)$ for the supremum of their success probability under the incidence law $\mu$ with finite-dimensional PPT states and arbitrary local measurements.

\begin{theorem}[Parity obstruction]\label{th:parity}
Let $i_1,\ldots,i_s$ be a nonempty list of rows such that
\begin{equation}\label{eq:parity}
 \sum_{k=1}^s b_{i_k}=1\quad\text{in }\F,\qquad
 \#\{k:j\in S_{i_k}\}\equiv0\pmod2\quad\text{for every }j.
\end{equation}
Set $L=\sum_k |S_{i_k}|$. If $\nu$ samples uniformly from the $L$ occurrences, counting repetitions, then
\begin{equation}\label{eq:main}
 1-\PP(B,\nu)\ge\frac{1}{L^2(L+1)^2}.
\end{equation}
\end{theorem}

The result rules out a sequence of PPT strategies of increasing dimensions with loss tending to zero. The same argument controls a nonuniform law by a sum of reciprocal probabilities. In particular the loss stays positive under every fixed full-support law on an inconsistent finite system.

Write $\TT$ for the value over all finite-dimensional tensor-product strategies and $\QC$ for the commuting-operator value. Denote by $B_0$ the explicit system of \cite[Sections 6--7]{WZ}. Each equation has three variables. A distinguished set $\OO$ of 36 incidences belongs to twelve of its rows. For $0<\alpha<1$ let $\mu_\alpha$ be uniform separately on $\OO$ and its complement, with respective total masses $1-\alpha$ and $\alpha$.

\begin{theorem}[Separation on fixed equations]\label{th:three}
For $\alpha=10^{-7}$ the following inequalities hold for $B_0$ under $\mu_\alpha$:
\begin{equation}\label{eq:values}
 \PP\le 1-\frac{1-\alpha}{80208},\qquad
 1-\alpha\le \TT < \QC=1.
\end{equation}
In particular,
\begin{equation}\label{eq:decimal}
 \PP+0.00001236<\TT<\QC=1.
\end{equation}
\end{theorem}

Two distinct mechanisms enter this statement. On $\OO$ alone the PPT loss is bounded away from zero while the tensor value is one. The other rows prevent arbitrarily accurate finite-dimensional realizations of the whole system. Giving them small positive probability preserves that obstruction. The size of the second gap remains unspecified.

The equations of Theorem~\ref{th:three} were already present in \cite{WZ}. The new comparison involves the PPT value. Bound entanglement can violate Bell inequalities \cite{VB}, and Huff \cite{Huff} reports a finite test with a perfect PPT strategy and no perfect classical strategy. The requirement that one player supply an assignment and the other reproduce a single bit is essential to our argument.

\subsection{Relation to earlier methods}
The operator formulation of linear systems connects perfect strategies to representations of a solution group \cite{CLS,S}. Approximate representations control the dimensions required near the optimal value \cite{SV}. Excluding a perfect finite-dimensional strategy alone would not give $\TT<1$. We use the uniform gap of \cite{WZ}, which draws on the matrix approximation results of \cite{Th,ALT}. For a related explicit separation see Gao, Yu and Zhi \cite{GYZ}.

For particular systems a robust self-test supplies a PPT obstruction. Suppose local extraction channels produce a state approaching a maximally entangled pair of dimension $d>1$ as the test loss tends to zero. Local channels preserve PPT, whereas the overlap of a PPT state with that pair is at most $1/d$. Indeed the partial transpose of the target projection is the swap divided by $d$. Robust self-testing of magic-square correlations and of linear constraint systems provides relevant examples \cite{Wu,CS}. Our argument works with an arbitrary parity certificate, including cases in which no perfect tensor strategy exists. It needs no description of the near-optimal state.

The use of positivity after transposition to constrain observable correlations has a substantial history in device-independent bounds \cite{M}. A related argument in a public discussion by MrTheorem \cite{MT} uses partial transposition to estimate commutators and transport words for near-synchronous projective correlations. Our question sets need not coincide. We compare the two orders of an entire suffix and use a binary contradiction to bound one loss functional.

\subsection{Why use the same equations?}
An unrestricted existence assertion admits an elementary construction. Take a test with a perfect tensor strategy and a PPT gap $g>0$, and a second test with a perfect commuting strategy and a uniform tensor gap. Include the test label in both questions. With weight $t$ on the second, the PPT loss is at least $(1-t)g$ and the optimal tensor loss is at most $t$. The second component forces positive tensor loss for $t>0$. A product of the commuting realizations wins perfectly. Taking $t<g/(1+g)$ gives three values.

Here the distinguished rows share variables with the ambient presentation. The local strategy must use a single Bob measurement for each such variable, including when it is tested outside the distinguished rows. The local strategy extends because Alice can use an arbitrary legal output on every other row. The obstruction against PPT strategies, in contrast, is a restriction argument. These two directions of comparison will be kept separate.

\section{The incidence test and its three values}

Let $I,J$ be nonempty finite row and column sets. Write $\E=\{(i,j):j\in S_i\}$ and $\mathcal A_i=\{0,1\}^{S_i}$. For $q=(i,j)$ define the winning event
\[
 W_q=\{(a,c)\in\mathcal A_i\times\{0,1\}:
           \textstyle\sum_{k\in S_i}a_k=b_i\pmod 2,\ a_j=c\}.
\]
All losses below are conditional on the questions unless a distribution is displayed.

\subsection{States and measurements}
A tensor strategy consists of a positive trace-one matrix $\rho$ on $H_A\otimes H_B$ and positive operators $P_{i,a}$ and $Q_{j,c}$ with
\[
 \sum_{a\in\mathcal A_i}P_{i,a}=I_A,\qquad Q_{j,0}+Q_{j,1}=I_B.
\]
Both spaces have arbitrary positive finite dimension. Its loss at $q$ is
\begin{equation}\label{eq:loss}
 p_q=1-\sum_{(a,c)\in W_q}\tr\bigl(\rho(P_{i,a}\otimes Q_{j,c})\bigr).
\end{equation}
The value $\TT(B,\mu)$ is the supremum of $1-\sum_q\mu(q)p_q$ over these strategies. Requiring $\rho^\Gamma\ge0$ defines $\PP(B,\mu)$, where $\Gamma$ transposes the second factor in a fixed orthonormal basis. Changing this basis conjugates the partial transpose by a local unitary.

In the commuting model there is a unit vector $\xi$ in a Hilbert space $H$ and two families of POVMs on $H$, with $[P_{i,a},Q_{j,c}]=0$ for every choice of indices. The joint probabilities are $\langle\xi,P_{i,a}Q_{j,c}\xi\rangle$. The supremum is $\QC(B,\mu)$. A tensor strategy can be purified with an ancillary space on one side to give a commuting strategy. In comparing PPT strategies we keep the original mixed state.

\subsection{A simultaneous reduction}
The next reduction must work incidence by incidence. Preserving only one average would not suffice for the weighted estimates.

\begin{lemma}\label{lem:dilate}
Every finite-dimensional PPT strategy admits a finite-dimensional PPT strategy with projective measurements, only satisfying outputs on Alice's side, and no greater loss at any incidence.
\end{lemma}
\begin{proof}
For each row choose one satisfying assignment, which exists because the support is nonempty. Add the effects of all invalid outputs to its effect and replace those invalid effects by zero. The added terms have nonnegative joint probabilities and no winning event has been removed.

For a local POVM $(E_a)$ on $H$, the map
\[
 v\longmapsto \sum_a\sqrt{E_a}\,v\otimes e_a
\]
is an isometry since $\sum_a E_a=I$. Choose a common ancillary space with a distinguished basis vector $e_0$ and sufficient coordinates for every question, padding with zero effects. For each question extend the isometry on $H\otimes e_0$ to a unitary on the enlarged space. Conjugate the coordinate projections back by that unitary. Spare coordinates can be grouped with one legal outcome. Compression to $H\otimes e_0$ recovers the prescribed effects.

Let $V_A,V_B$ be the two embeddings and $V=V_A\otimes V_B$. Compression shows that $V\rho V^*$ realizes the repaired statistics. In the enlarged product bases,
\[
 (V\rho V^*)^\Gamma=(V_A\otimes\overline{V_B})\rho^\Gamma
                         (V_A\otimes\overline{V_B})^* .
\]
This is positive, and the trace of the embedded state is one. The embeddings may in fact be chosen real.
\end{proof}

\subsection{Reflections}
For the reduced strategy put
\[
 A_{ij}=\sum_{a\in\mathcal A_i}(-1)^{a_j}P_{i,a},
 \qquad B_j=Q_{j,0}-Q_{j,1}.
\]
These are self-adjoint unitaries. Orthogonality gives
\begin{equation}\label{eq:row}
 [A_{ij},A_{ik}]=0,\qquad
 \prod_{j\in S_i} A_{ij}=(-1)^{b_i}I_A .
\end{equation}
Indeed each joint output is an eigenspace for all the reflections in that row, and the product of its eigenvalues is the row sign. No relation is imposed between Alice's measurements on different rows. For Bob the same $B_j$ is used at every occurrence of $j$.

Write $\|X\|_\rho^2=\tr(\rho X^*X)$. Factoring $\rho=RR^*$ identifies this seminorm with the Hilbert--Schmidt norm of $XR$. Thus it satisfies the triangle inequality even when $\rho$ has a kernel. For unitary $U$,
\begin{equation}\label{eq:norm}
 \|UX\|_\rho=\|X\|_\rho,\qquad
 \|U-I\|_\rho^2=2-2\operatorname{Re}\tr(\rho U).
\end{equation}
There is generally no right invariance. If $\rho$ projects onto $e_1$, the projection onto $e_2$ has seminorm zero, but right multiplication by the swap of $e_1,e_2$ raises it to one.

Let $p_{ij}$ now refer to the reduced strategy. Its error in reflection form is
\begin{equation}\label{eq:reflection}
 e_{ij}:=\|A_{ij}\otimes B_j-I\|_\rho=2\sqrt{p_{ij}}.
\end{equation}
Indeed the expectation of $A_{ij}\otimes B_j$ is the probability of agreement minus the probability of disagreement. All assignments are valid, so disagreement accounts for the entire loss.

\section{Reversing a word in a state seminorm}
For a list $T=(q_1,\ldots,q_k)$ of incidences write
\[
 A(T)=A_{q_1}\cdots A_{q_k},\qquad
 B(T)=B_{j_1}\cdots B_{j_k},\qquad E(T)=\sum_{r=1}^k e_{q_r}.
\]
Here $j_r$ is the column of $q_r$. The empty list gives identity products and cost zero. Let $\rev T$ denote the reversed list. All sums count multiplicities.

\begin{lemma}[Two orders]\label{lem:two}
For every such list,
\begin{align}
 \|A(T)\otimes B(T)-I\|_\rho&\le E(T),\label{eq:direct}\\
 \|A(T)\otimes B(\rev T)-I\|_\rho&\le E(T).\label{eq:reverse}
\end{align}
\end{lemma}
\begin{proof}
For unitaries $U_1,\ldots,U_k$ telescope in the order
\[
 U_1\cdots U_k-I=\sum_{r=1}^k U_1\cdots U_{r-1}(U_r-I).
\]
Left invariance in \eqref{eq:norm} gives \eqref{eq:direct} with $U_r=A_{q_r}\otimes B_{j_r}$.

Set $\sigma=\rho^\Gamma$. It has trace one and is positive by assumption. The identity
\begin{equation}\label{eq:pair}
 \tr(\sigma(C\otimes D^{\mathsf T}))=\tr(\rho(C\otimes D))
\end{equation}
holds for arbitrary matrices $C,D$ by expansion in matrix units. Thus $A_{q_r}\otimes B_{j_r}^{\mathsf T}$ has the same error in $\sigma$ as $U_r$ has in $\rho$. Applying the telescoping identity in this second seminorm bounds
\[
 \bigl\|A(T)\otimes
  (B_{j_1}^{\mathsf T}\cdots B_{j_k}^{\mathsf T})-I\bigr\|_\sigma
 \le E(T).
\]
The second factor equals $B(\rev T)^{\mathsf T}$. Both products are unitary, so applying the second identity of \eqref{eq:norm} before \eqref{eq:pair} gives \eqref{eq:reverse}.
\end{proof}

\begin{proposition}[Suffix reversal]\label{prop:reverse}
For arbitrary lists $P,T$,
\begin{equation}\label{eq:suffix}
 \|I_A\otimes(B(PT)-B(P\,\rev T))\|_\rho\le 2E(T).
\end{equation}
\end{proposition}
\begin{proof}
Subtract the two products in Lemma~\ref{lem:two}. The triangle inequality bounds the difference by $2E(T)$. Left multiplication by $A(T)^*\otimes B(P)$ removes Alice's word and restores Bob's prefix.
\end{proof}

The cost of the prefix is zero. This matters when a long prefix survives several rounds of cancellation. Reversing an internal segment while leaving a right tail would require an estimate in the state conjugated by that tail. There is a useful way to obtain such estimates when the tail is itself well tested.

\begin{lemma}[Transport past a tail]\label{lem:tail}
Let $D$ act on Bob's space and let $T$ be any list. Then
\[
 \|I_A\otimes DB(T)\|_\rho\le
 \|I_A\otimes D\|_\rho+\|D\|_{\rm op} E(T).
\]
\end{lemma}
\begin{proof}
Multiply by $A(T)\otimes I_B$ on the left. The result is
\[
 I_A\otimes D+(I_A\otimes D)(A(T)\otimes B(T)-I).
\]
Apply \eqref{eq:direct} and $\|XYR\|_2\le\|X\|_{\rm op}\|YR\|_2$, where $\|\cdot\|_2$ is the Hilbert--Schmidt norm.
\end{proof}

For example, setting $D=[B_j,B_k]$ gives an internal adjacent interchange with error at most $2(e_{ij}+e_{i'k})+2E(T)$ by Proposition~\ref{prop:reverse}. A long sequence of adjacent interchanges can repeatedly charge the same tail. The following elimination avoids this expense.

\section{Parity contradictions and cancellation}

\begin{proof}[Proof of Theorem~\ref{th:parity}]
Apply Lemma~\ref{lem:dilate} and concatenate all occurrences of each selected row, choosing any order within that row. Call the resulting word $W$. Equation~\eqref{eq:row} and the odd sign in \eqref{eq:parity} give $A(W)=-I_A$. Consequently
\begin{equation}\label{eq:negative}
 \|I_A\otimes B(W)+I\|_\rho\le E(W).
\end{equation}

In any nonempty remaining word take the last occurrence $y$ and an earlier occurrence $x$ of its column. Such an occurrence exists by even multiplicity. Write the word as $P x T y$. Reversing the suffix $T y$ produces $P x y\,\rev T$. Since the Bob reflections at $x,y$ coincide, the adjacent pair disappears exactly. The remaining word $P\,\rev T$ again has even multiplicities. If $T$ was empty, delete the pair directly.

There are $L/2$ deletions. At each one the cost of replacing the current product by the next is at most $2E(W)$, since only surviving occurrences are used. The empty product is the identity. Combining the accumulated cost with \eqref{eq:negative} gives
\[
 2=\|2I\|_\rho\le (L+1)E(W)
 \le 2(L+1)\sqrt{L\sum_{q\in W}p_q}.
\]
The uniform average of the original losses is at least that of the reduced losses. Squaring and dividing gives \eqref{eq:main}.
\end{proof}

\begin{corollary}\label{cor:class}
For every finite binary system with nonempty rows and every full-support incidence law,
\[
 \PP(B,\mu)=1\quad\Longleftrightarrow\quad
 B\text{ has a classical solution}.
\]
\end{corollary}
\begin{proof}
Write the system as $Ax=b$. If $b$ lies outside the image of $A$, there exists a binary linear functional $y$ vanishing on that image and satisfying $y(b)=1$. The rows indexed by the support of $y$ satisfy \eqref{eq:parity}. For their uniform law $\nu$, the minimum of $\mu(q)/\nu(q)$ on the support of $\nu$ is positive. Multiplying \eqref{eq:main} by that minimum gives positive loss under $\mu$. A solution gives a deterministic product strategy.
\end{proof}

A row sampled on a proper subset of its columns can always be repaired at an untested column. The next statement identifies the exact role of the support.

\begin{corollary}\label{cor:support}
For an arbitrary incidence law let $I_+$ consist of the rows tested with positive probability at every one of their columns. Then $\PP(B,\mu)=1$ if and only if the subsystem on $I_+$ is consistent.
\end{corollary}
\begin{proof}
An inconsistent subsystem gives a contradiction with positive probability at every occurrence, so the preceding comparison still applies. Conversely extend a solution of that subsystem arbitrarily to all columns. Bob uses this assignment. On a remaining row Alice copies its tested bits and, if necessary, flips one untested bit to obtain the row parity.
\end{proof}

\subsection{A rank-dependent consequence}
The length of a certificate can be estimated before its letters are ordered. Let $r$ be the rank of the binary incidence matrix, and let $k$ be the largest number of variables in a row.

\begin{proposition}\label{prop:rank}
If $B$ is inconsistent and $\mu$ is positive on every incidence, then
\[
 1-\PP(B,\mu)\ge
 \frac{\min_{q\in\E}\mu(q)}{k(r+1)(k(r+1)+1)^2}.
\]
\end{proposition}
\begin{proof}
Choose a basis of the row space from the given rows. Every other row is a sum of basis rows. If each such sum gave the correct right hand side as well, the right hand sides would define a linear functional on the row space. Extending it to the ambient space would solve the system. Hence one row and at most $r$ basis rows give a contradiction. Its occurrences are distinct as incidences and $L\le k(r+1)$. Its total loss is at least $1/(L(L+1)^2)$ by Theorem~\ref{th:parity}. Multiply by the minimum mass.
\end{proof}

\section{Weighted certificates}\label{sec:weighted}
A suffix containing a single letter need never be reversed. More generally many letters leave the word before the most expensive reversals. We now record the cost of a deletion order exactly.

\begin{definition}
Fix an ordered list $W$ satisfying \eqref{eq:parity}, with the occurrences of each row consecutive. A reduction consists of suffix reversals and free deletions of adjacent occurrences of the same column, ending at the empty word. Mark each original occurrence $a$ separately, and let $r_a$ count how many reversed suffixes contain it. Define
\[
 c_a=1+2r_a,\qquad C_q=\sum_{a:\ q(a)=q}c_a .
\]
Here $q(a)$ is the incidence at the marked occurrence. Put $D=\{q:C_q>0\}$.
\end{definition}

\begin{theorem}[Weighted obstruction]\label{th:weight}
For every reduction and every PPT strategy one has
\begin{equation}\label{eq:root}
 \sum_{q\in D}C_q\sqrt{p_q}\ge1.
\end{equation}
Consequently, if $\mu$ is positive on $D$, then
\begin{equation}\label{eq:weighted}
 1-\PP(B,\mu)\ge
 \left(\sum_{q\in D}\frac{C_q^2}{\mu(q)}\right)^{-1}.
\end{equation}
\end{theorem}
\begin{proof}
The initial comparison \eqref{eq:negative} costs $e_{q(a)}$ for each marked occurrence. A reversal adds twice this error precisely for the marks in the suffix by \eqref{eq:suffix}. Free deletions preserve the product. The triangle inequality between $-I$ and $I$ gives
\[
 2\le\sum_a(1+2r_a)e_{q(a)}.
\]
Use \eqref{eq:reflection} and merge identical incidences. The resulting inequality for reduced losses implies the same inequality for the original losses by monotonicity. Applying Cauchy--Schwarz to $C_q/\sqrt{\mu(q)}$ and $\sqrt{\mu(q)p_q}$ gives \eqref{eq:weighted}.
\end{proof}

\begin{corollary}[Choice of weights]\label{cor:weight}
Fix the mass $s>0$ of $D$. Among the distributions on $D$ of mass $s$, the largest lower bound in \eqref{eq:weighted} is
\[
 \frac{s}{(\sum_q C_q)^2}.
\]
It is attained by $\mu(q)=sC_q/\sum_{q'}C_{q'}$ on $D$.
\end{corollary}
\begin{proof}
Apply Cauchy--Schwarz to $C_q/\sqrt{\mu(q)}$ and $\sqrt{\mu(q)}$. Equality holds exactly for the stated proportions.
\end{proof}

This optimizes the estimate for a fixed certificate. There is no claim that it minimizes the PPT value. In fact the exact classical loss on the twelve-row example below is determined by the smallest individual weight. Optimizing that quantity leads to a different distribution.

\subsection{Combining contradictions}
The individual constraints \eqref{eq:root} hold simultaneously. They can be combined even when the contradictions share incidences. Let $C^{(1)},\ldots,C^{(h)}$ be their coefficient vectors, extended by zero, and let $D$ be the union of their supports. For $\lambda$ in the probability simplex $\Delta_h$ put $C_\lambda=\sum_t\lambda_t C^{(t)}$.

\begin{proposition}\label{prop:mix}
For $\mu>0$ on $D$ one has
\[
 1-\PP(B,\mu)\ge
 \left(\min_{\lambda\in\Delta_h}\sum_{q\in D}
                 \frac{C_\lambda(q)^2}{\mu(q)}\right)^{-1}.
\]
This is the best lower bound on $\sum_{q\in D}\mu(q)x_q^2$ obtained by imposing just $x_q\ge0$ and $C^{(t)}\cdot x\ge1$ for every $t$.
\end{proposition}
\begin{proof}
Every convex combination satisfies \eqref{eq:root}, so the bound follows from the same weighted inequality. For sharpness of the relaxation, let $C$ minimize the squared norm for the inner product
\[
 \langle u,v\rangle_\mu=\sum_{q\in D}u_qv_q/\mu(q)
\]
over the convex hull of the coefficient vectors. Write $d=\langle C,C\rangle_\mu>0$. Differentiation along the segment from $C$ to $C^{(t)}$ gives $\langle C,C^{(t)}\rangle_\mu\ge d$. Hence $x_q=C_q/(\mu(q)d)$ is feasible and has objective $1/d$.
\end{proof}

For disjoint supports this formula gives the sum of the separate lower bounds. Indeed the squared norm of $C_\lambda$ is then $\sum_t d_t\lambda_t^2$, where $d_t$ is the squared norm of $C^{(t)}$. Its minimum is $(\sum_t d_t^{-1})^{-1}$ by another application of Cauchy--Schwarz. For overlapping supports the cross terms measure exactly the loss in this relaxation due to counting the same incidences twice.

\section{A twelve-row subsystem}\label{sec:wheel}
We now describe the entire local calculation. The ambient system enters only in Section~\ref{sec:global}. Use sign notation for binary variables, with bit $x$ represented by $(-1)^x$. In a row of three variables the prescribed product is the sign of its right hand side.

\subsection{Equations}
Take subscripts modulo four. Let $z_0=z_2$ and $z_1=z_3$ be the two boundary variables. The other sixteen variables are $a_i,b_i,c_i,d_i$ for $0\le i<4$, where $b_i$ here denotes a variable. The rows, numbered from zero, are
\begin{equation}\label{eq:wheel}
\begin{array}{c|c|c}
 \text{row}&\text{ordered variables}&\text{sign}\\ \hline
 3i &(z_i,a_i,b_i)&(-1)^{[i=0]}\\
 3i+1 &(a_{i+1},b_i,c_i)&+1\\
 3i+2 &(c_i,d_i,d_{i+1})&+1 .
\end{array}
\end{equation}
The brackets denote an indicator. This is the odd wheel of \cite[Section 10]{WZ}. All eighteen columns appear twice and only the first row has negative sign. The complete list of rows thus satisfies \eqref{eq:parity}. The representation of each column by an edge between its two rows places the subsystem within the graph incidence setting of \cite{PRS}.

\begin{proposition}\label{prop:class}
For any probability law $\nu$ on these 36 positions, the classical value satisfies
\[
 1-\cl=\min_{q\in\OO}\nu(q).
\]
\end{proposition}
\begin{proof}
It suffices to consider a deterministic strategy. Bob determines a complete assignment. Some row is violated, and a valid Alice answer must disagree on at least one of its entries. An invalid answer loses on every entry in that row.

For the converse start with all signs positive. The only violation is in row zero. The graph formed using just the sixteen auxiliary columns is connected: the $d_i$ join the third rows in a cycle, $c_i$ connects each third row to the corresponding second row, and $b_i$ connects that row to the first. Flipping the signs along a path moves the violation to either endpoint from the other. Move it to a row containing a least-weight incidence and let Alice flip just that entry in her reply. This realizes the bound.
\end{proof}

The same argument works in the ambient system with all other columns positive, since the auxiliary columns of the wheel occur nowhere else and all remaining row signs are positive. This is the weighted classical calculation of \cite{WZ}. Under uniform sampling of the wheel the classical loss is $1/36$. This is an upper bound on the optimal PPT loss, in the opposite direction to the estimate we seek.

\subsection{A reduction that can be checked by hand}
Number the positions within each row by $0,1,2$. The occurrence of index $k$ in row $r$ has permanent label $3r+k$. Start by concatenating the triples in the order
\begin{equation}\label{eq:order}
 (11,9,10,0,6,8,7,3,2,1,5,4).
\end{equation}
The product of Alice's word remains $-I$ because every whole row has scalar product. The probability law has not changed.

In Table~\ref{tab:steps}, $n$ is the current length and $k$ is the position of the earlier mate of the last letter, now counting from one. The last two columns give permanent labels before each deletion. If $k=n-1$, simply discard the final pair. Otherwise reverse positions $k+1$ through $n$, then discard positions $k,k+1$.

\begin{table}[ht]
\caption{A reduction of the odd wheel. Positions change after a reversal, while labels travel with their occurrences.}\label{tab:steps}
\centering
\begin{tabular}{rrrr|rrrr}
$n$&$k$&$x$&$y$&$n$&$k$&$x$&$y$\\ \hline
36&31&15&14&18&15&18&0\\
34&27&8&16&16&10&4&2\\
32&23&10&3&14&13&6&5\\
30&25&13&11&12&3&35&7\\
28&14&19&12&10&5&9&27\\
26&21&22&20&8&7&24&23\\
24&5&28&21&6&3&17&25\\
22&20&31&29&4&1&33&32\\
20&17&1&30&2&1&26&34
\end{tabular}
\end{table}

For example, the last two triples initially have labels $(15,16,17)$ and $(12,13,14)$. Labels 15 and 14 both name $c_1$. The first reversal charges labels $16,17,12,13,14$. After deleting the two copies of $c_1$ the last four labels are $13,12,17,16$. Label 16 now pairs with label 8, both naming $d_1$.

To check the arithmetic, initialize every coefficient to one, add two to the coefficient of each label in each reversed suffix, and retain the coefficients of deleted labels. In increasing row order the result is
\begin{equation}\label{eq:costs}
\begin{array}{c|rrr@{\qquad}c|rrr}
r& C_{3r}&C_{3r+1}&C_{3r+2}&r&C_{3r}&C_{3r+1}&C_{3r+2}\\ \hline
0&7&3&7&6&3&1&5\\
1&5&9&11&7&7&3&9\\
2&11&13&1&8&11&13&15\\
3&7&1&5&9&5&1&5\\
4&11&7&3&10&7&3&15\\
5&1&5&17&11&1&3&1
\end{array}
\end{equation}
Here each incidence occurs only once. Direct addition gives
\[
 \sum_q C_q=232,\qquad \sum_q C_q^2=2228 .
\]
The first sum also follows by adding twice the lengths of the nontrivially reversed suffixes to 36.

\begin{proposition}\label{prop:local}
The uniform law $\nu_0$ on $\OO$ and the law $\nu_C(q)=C_q/232$ satisfy
\[
 1-\PP(B_0,\nu_0)\ge\frac{1}{80208},\qquad
 1-\PP(B_0,\nu_C)\ge\frac{1}{53824}.
\]
\end{proposition}
\begin{proof}
Insert \eqref{eq:costs} into Theorem~\ref{th:weight} and Corollary~\ref{cor:weight}. The denominators are $36\cdot2228$ and $232^2$, respectively. Measurements involving only the other rows have no effect on these estimates.
\end{proof}

For comparison, the length estimate alone gives denominator $36^2\cdot37^2=1774224$. Applying the same deletion rule to increasing row order gives squared coefficient sum 3188 and denominator 114768. Only the order of multiplication in the proof distinguishes this latter estimate from 80208. Finding the best order is a separate finite optimization problem.

\section{The finite-dimensional comparison}\label{sec:four}
The obstruction in Proposition~\ref{prop:local} is specific to the state restriction. We give the witness from \cite[Section 10]{WZ} explicitly to exhibit the alignment of the repeated columns and the exact comparisons used later.

\subsection{A representation on two qubits}
Write $I$ for the two-dimensional identity and put
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Y=\begin{pmatrix}0&-\mathrm i\\\mathrm i&0\end{pmatrix},\quad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Within the next table a pair of letters stands for a tensor product. Associate a reflection $U_j$ to each column as follows:
\begin{equation}\label{eq:table}
\begin{array}{c|ccccc}
 i&z_i&a_i&b_i&c_i&d_i\\ \hline
 0&IZ&ZI&-ZZ&YX&IX\\
 1&-XY&-XY&II&IZ&YI\\
 2&IZ&IZ&II&YZ&YZ\\
 3&-XY&YZ&ZX&IX&II
\end{array}
\end{equation}
The two boundary identifications are respected. Ordinary multiplication of the displayed operators gives the following three lists, in order of $i$:
\begin{align*}
 (U_{a_i}U_{b_i})_i&=(-IZ,-XY,IZ,-XY),\\
 (U_{a_{i+1}}U_{b_i})_i&=(YX,IZ,YZ,IX),\\
 (U_{d_i}U_{d_{i+1}})_i&=(YX,IZ,YZ,IX).
\end{align*}
For instance $(Y\otimes Z)(Z\otimes X)=-X\otimes Y$. In each triple the product of two reflections is the third up to sign. That product is self-adjoint, so its factors commute. Each then commutes with the third. This verifies all row commutations as well as all signs.

\begin{lemma}\label{lem:witness}
There is a strategy of local dimensions $(4,4)$ on the full system with zero loss at every incidence of $\OO$.
\end{lemma}
\begin{proof}
Let $\xi=\frac12\sum_{r=1}^4 e_r\otimes e_r$ and let $E_{j,c}=(I+(-1)^c U_j)/2$. For each distinguished row $i$, Alice uses
\[
 P_{i,a}=\prod_{j\in S_i} E_{j,a_j}.
\]
The factors commute and are projections. Expanding the product of the sums $E_{j,0}+E_{j,1}$ shows completeness. On the range of $P_{i,a}$ each $U_j$ has eigenvalue $(-1)^{a_j}$, so an assignment of the wrong sign has zero projection.

Bob's effects are $E_{j,c}^{\mathsf T}$. The identity
\[
 (I\otimes D^{\mathsf T})\xi=(D\otimes I)\xi
\]
makes the joint probability zero whenever $a_j\ne c$, since $P_{i,a}E_{j,c}=0$. For any unused column choose a fixed binary measurement, and on each remaining row choose a fixed valid answer. This completes the strategy without changing the probability at any position in $\OO$.
\end{proof}

In particular the local tensor value one is attained. The state used above has partial transpose equal to the swap divided by four, which has a negative eigenvalue on the antisymmetric subspace. The explicit comparison of values is stronger than this observation about a single realization: it precludes every PPT realization even in the limit.

\subsection{A noise calculation}
The same table provides a simple check of the scales. Replace the shared pure state by
\[
 \rho_\eta=(1-\eta)|\xi\rangle\langle\xi|+\eta I_{16}/16,
 \qquad 0\le\eta\le1.
\]
For a traceless column, agreement on the maximally mixed component has probability $1/2$ because Bob is unbiased and the two local outcomes are independent. For an identity column there is agreement with certainty. The three identity columns $b_1,b_2,d_3$ account for six incidences. Thus, under $\nu_0$, the loss is exactly
\[
 \frac{30}{36}\,\frac{\eta}{2}=\frac{5\eta}{12}.
\]
By Proposition~\ref{prop:local} this particular measurement scheme certifies non-PPT correlations whenever $\eta<12/(5\cdot80208)$. Here certification means that no PPT strategy produces the observed score under the specified test. The condition is only sufficient. Indeed the smallest eigenvalue of $\rho_\eta^\Gamma$ is $-(1-\eta)/4+\eta/16$, which remains negative for every $\eta<4/5$. Identifying the state from its preparation and certifying its resource from a single observed score are different tasks.

\section{Passage to the full system}\label{sec:global}
We first state the comparison independently of the presentation. Let $\nu$ be supported on the incidences of a subcollection of rows, let $\tau$ be supported on the complement, and write $\mu_\alpha=(1-\alpha)\nu+\alpha\tau$. Let $u$ be a reference law positive everywhere.

\begin{proposition}\label{prop:transfer}
Suppose the following hold for the full system.
\begin{enumerate}
\item Every PPT strategy has loss at least $g>0$ under $\nu$.
\item Some tensor strategy has zero loss under $\nu$ and loss at most $h$ under $\tau$.
\item Every tensor strategy loses at least $\delta>0$ under $u$.
\item There is a commuting strategy with zero loss at every incidence.
\end{enumerate}
Then for $m_\alpha=\min_{q\in\E}\mu_\alpha(q)/u(q)$,
\begin{align}
 \PP(B,\mu_\alpha)&\le 1-(1-\alpha)g,\label{eq:pt}\\
 1-\alpha h\le \TT(B,\mu_\alpha)&\le1-m_\alpha\delta,\label{eq:tensor}\\
 \QC(B,\mu_\alpha)&=1.\label{eq:comm}
\end{align}
In particular, full support and $\alpha<g/(g+h)$ imply three strictly ordered values.
\end{proposition}
\begin{proof}
Drop the nonnegative complementary loss in the first comparison. Evaluate the tensor strategy in the second hypothesis for the lower bound. For every tensor strategy with incidence losses $p_q$ one has
\[
 \sum_q\mu_\alpha(q)p_q\ge m_\alpha\sum_q u(q)p_q\ge m_\alpha\delta.
\]
The right side is uniform over dimensions, hence the same upper bound holds after taking the supremum of scores. The commuting strategy has score one for any distribution.
\end{proof}

\subsection{The input from the non-hyperlinear construction}
We specify the object from \cite{WZ} by reference to its finite presentation and isolate exactly what is needed from that construction. Each signed word in the list of \cite[Section 6]{WZ} contributes a cycle of triples of the form \eqref{eq:wheel}, with its own length. The four auxiliary columns per position belong only to that cycle. Boundary letters are shared according to the original word list. The distinguished negative word alternates two letters and has length four. All other cycle signs are positive.

If $M$ is the total length of the word list, the system has $3M$ rows, $364+4M$ columns and $N=9M$ incidences. The counting estimate of \cite[Section 10]{WZ} gives $M\ge 2^{278}$. We only need $N\ge72$. The uniform incidence test satisfies
\begin{equation}\label{eq:old}
 \TT(B_0,u)\le 1-\delta,\qquad \delta>0.
\end{equation}
It also has a perfect commuting realization. These statements use the global relations, in contrast to the local computations in Sections~\ref{sec:wheel} and~\ref{sec:four}.

For clarity, the solution group has a central involution $J$ and one involution per column, with within-row commutations and row products $J^{b_i}$. In the construction of \cite{WZ}, $J$ survives in the group but maps to the identity under every homomorphism into a tracial matrix ultraproduct. The negative central subspace in the regular representation yields the commuting realization. Near-perfect tensor strategies would yield matrix approximations retaining the negative sign. We invoke the proved conclusion \eqref{eq:old} rather than an assumption about the rate at which those approximations fail.

\begin{proof}[Proof of Theorem~\ref{th:three}]
Take $\nu=\nu_0$ and $\tau$ uniform on the $N-36$ other incidences. The density ratio is
\[
 \frac{\mu_\alpha(q)}{u(q)}=
 \begin{cases}
 N(1-\alpha)/36,&q\in\OO,\\
 N\alpha/(N-36),&q\notin\OO.
 \end{cases}
\]
At $\alpha=10^{-7}$ both expressions are at least $\alpha$. Apply Proposition~\ref{prop:transfer} with $g=1/80208$ from Proposition~\ref{prop:local}, $h=1$ from Lemma~\ref{lem:witness}, and $\delta$ from \eqref{eq:old}. This proves \eqref{eq:values}. Subtracting gives
\[
 \TT-\PP\ge\frac{1-\alpha}{80208}-\alpha
 =\frac{1102199}{89120000000}>\frac{1236}{10^8}.
\]
This proves the stated strict comparison.
\end{proof}

\subsection{A refinement and a trade-off}
Every complementary row has three distinct variables. Alice can answer uniformly among its four valid assignments independently of Bob. Each requested bit is uniform, even when Bob's column was fixed by the local table. This gives $h=1/2$ in Proposition~\ref{prop:transfer}. For $\nu=\nu_C$ and $0<\alpha\le1/2$ one therefore has
\begin{equation}\label{eq:alternative}
 \TT-\PP\ge\frac{1-\alpha}{53824}-\frac{\alpha}{2},
 \qquad \QC-\TT\ge m_\alpha\delta .
\end{equation}
The first estimate is strictly positive for $0<\alpha<1/26913$. The second is positive throughout the indicated range. Even without a numerical $\delta$ this gives an interval of laws with strict separation.

The competing dependence on $\alpha$ explains why optimizing the first comparison alone can be misleading. At $\alpha=0$ the four-dimensional strategy is perfect. For small $\alpha$ the second gap is at most $\alpha/2$, regardless of how strong the PPT obstruction is. At the opposite endpoint Alice and Bob can answer with positive signs everywhere because none of the remaining rows has negative sign. Both endpoint tests lose a strict inequality.

\section{A lower bound on the negativity}\label{sec:neg}
The reversal argument also gives a quantitative conclusion when the state is allowed to have a nonpositive partial transpose. Write
\[
 \rho^\Gamma=\sigma_+-\sigma_-,\qquad
 \sigma_\pm\ge0,\quad \sigma_+\sigma_-=0,\qquad
 t=\tr\sigma_-=\frac{\|\rho^\Gamma\|_1-1}{2}.
\]
The number $t$ is the negativity in the convention of \cite{VW}. The argument will give a lower bound for $t$ from conditional loss probabilities. Such a bound is meaningful without knowing the local dimensions or the measurement operators.

\subsection{The cost of a reversed letter}
The preprocessing in Lemma~\ref{lem:dilate} does not change $t$. Repair changes only the output labels and their effects. The subsequent transformation of $\rho^\Gamma$ is an isometric embedding, hence preserves its nonzero spectrum. We can therefore keep the same notation for the reduced strategy. For a positive matrix $D$ of arbitrary trace write
\[
 \|X\|_D^2=\tr(DX^*X).
\]
Left invariance and the triangle inequality still hold, and the unitary identity becomes
\[
 \|U-I\|_D^2=2\tr D-2\operatorname{Re}\tr(DU).
\]

\begin{lemma}\label{lem:negword}
For any finite-dimensional tensor strategy after preprocessing and any list $T$ one has
\[
 \|A(T)\otimes B(\rev T)-I\|_\rho
 \le 2\sum_{a\in T}\sqrt{p_{q(a)}+t}.
\]
\end{lemma}
\begin{proof}
For a unitary $V$ put $F_D(V)=\tr(D(V-I)^*(V-I))$, defined by linearity even when $D$ is not positive. For $V=A_{ij}\otimes B_j^{\mathsf T}$, the pairing \eqref{eq:pair} and the expansion of the square give
\[
 F_{\rho^\Gamma}(V)=4p_{ij}.
\]
Since $0\le (V-I)^*(V-I)\le4I$, we obtain
\[
 F_{\sigma_+}(V)=F_{\rho^\Gamma}(V)+F_{\sigma_-}(V)
                   \le 4p_{ij}+4t.
\]
Now take the product $V(T)$ of these unitaries in the order of $T$. Telescoping in the positive seminorm associated with $\sigma_+$ gives
\[
 \sqrt{F_{\sigma_+}(V(T))}
   \le 2\sum_{a\in T}\sqrt{p_{q(a)}+t}.
\]
The subtraction of the negative part has the favorable sign for this product:
\begin{align*}
 \|A(T)\otimes B(\rev T)-I\|_\rho^2
   &=F_{\rho^\Gamma}(V(T))\\
   &=F_{\sigma_+}(V(T))-F_{\sigma_-}(V(T))\\
   &\le F_{\sigma_+}(V(T)).
\end{align*}
The first equality follows by expanding the unitary square before transposition. Thus the use of a seminorm was confined to positive matrices.
\end{proof}

This estimate pays for negativity only in the reversed comparison. The direct estimate remains \eqref{eq:direct}. A reduction with few reversals therefore controls the penalty more tightly than treating the two comparisons identically.

\begin{theorem}\label{th:neg}
For any reduction as in Section~\ref{sec:weighted}, let $R=\sum_a r_a$ count the total number of occurrences in its reversed suffixes. Every finite-dimensional tensor strategy satisfies
\begin{equation}\label{eq:neg}
 1\le\sum_{q\in D}C_q\sqrt{p_q}+R\sqrt t .
\end{equation}
If $R>0$ and $\mu$ is positive on $D$, write
\[
 \epsilon=\sum_{q\in\E}\mu(q)p_q,\qquad
 K_\mu=\sum_{q\in D}C_q^2/\mu(q).
\]
Then
\begin{equation}\label{eq:negfinal}
 t\ge \frac{(1-\sqrt{K_\mu\epsilon})_+^2}{R^2},
 \qquad x_+=\max\{x,0\}.
\end{equation}
\end{theorem}
\begin{proof}
For each reversed suffix $T$, use \eqref{eq:direct} and Lemma~\ref{lem:negword} and divide the resulting cost by two. Each reversed occurrence contributes at most
\[
 \sqrt{p_{q(a)}}+\sqrt{p_{q(a)}+t}
       \le 2\sqrt{p_{q(a)}}+\sqrt t .
\]
The initial word contributes $\sqrt{p_{q(a)}}$ for every occurrence after the same division. Summing gives \eqref{eq:neg}. Replacing repaired losses by the original ones only increases its right hand side. Apply weighted Cauchy--Schwarz and solve for $\sqrt t$.
\end{proof}

The case $R=0$ has a different interpretation. The original word freely reduces to the identity, so the obstruction holds for every tensor strategy without any PPT assumption. For the twelve rows of \eqref{eq:wheel}, the perfect tensor strategy rules out this case.

\begin{corollary}
For uniform testing of the twelve rows, every tensor realization with loss $\epsilon$ has
\[
 t\ge\frac{(1-\sqrt{80208\epsilon})_+^2}{9604}.
\]
In particular a perfect realization has negativity at least $1/9604$.
\end{corollary}
\begin{proof}
The coefficient sum in \eqref{eq:costs} is $36+2R=232$, so $R=98$. Apply Theorem~\ref{th:neg} with $K_\mu=80208$.
\end{proof}

The estimate uses only a scalar statistic. With access to the separate losses the stronger statement \eqref{eq:neg} applies directly. For instance, errors concentrated on labels with coefficient one cost less than the same errors at label 17, which has coefficient seventeen. This is a property of the chosen reduction and need not be intrinsic to those measurements.

\subsection{Bounds without an optimized order}
The number $R$ always admits a simple upper bound for the last-letter algorithm. At length $2j$ at most $2j-1$ occurrences are reversed. The final pair costs nothing. Hence for $L=2m$ one has $R\le m^2-1$. Combining this with $c_a\le L+1$ gives, for uniform occurrence loss $\epsilon$,
\[
 1\le L(L+1)\sqrt\epsilon+(m^2-1)\sqrt t .
\]
This estimate is also valid with repeated incidences, since one may apply Cauchy--Schwarz on marked occurrences before merging. In particular every perfect finite-dimensional realization of a parity contradiction of length $L>2$ has $t\ge (L^2/4-1)^{-2}$. This last conclusion requires no self-testing property and no distinguished representation.

\section{Stability under changes of the sampling law}\label{sec:stability}
The two strict inequalities in Theorem~\ref{th:three} respond differently to perturbations of the question distribution. Additive control suffices for the first. For the second, a pointwise lower comparison is often more useful, since the original gap need not be known numerically.

\begin{proposition}\label{prop:stability}
For any one of the three models and any two laws $\lambda,\mu$ on the same finite set of incidences, the values satisfy
\[
 |\omega(B,\lambda)-\omega(B,\mu)|
 \le d_{\rm TV}(\lambda,\mu)
 :=\frac12\sum_{q\in\E}|\lambda(q)-\mu(q)|.
\]
If $\lambda(q)\ge c\mu(q)$ for every $q$ and some $c\ge0$, then
\[
 1-\omega(B,\lambda)\ge c(1-\omega(B,\mu)).
\]
\end{proposition}
\begin{proof}
For a fixed strategy the score is the expectation of a function with values in $[0,1]$. Its change is bounded above by the sum of the positive parts of $\lambda(q)-\mu(q)$, and below by the negative of the same quantity. The bounds survive taking suprema over the same strategy set. For the second assertion compare the losses pointwise and take infima.
\end{proof}

\begin{corollary}\label{cor:stability}
Let $\mu=\mu_{10^{-7}}$ be the law of Theorem~\ref{th:three}. For every full-support law $\lambda$ with
\[
 d_{\rm TV}(\lambda,\mu)\le 0.00000618
\]
one still has $\PP(B_0,\lambda)<\TT(B_0,\lambda)<\QC(B_0,\lambda)=1$.
\end{corollary}
\begin{proof}
Each of the first two values changes by at most half the strict lower bound in \eqref{eq:decimal}. For the right-hand inequality use the positive minimum of $\lambda(q)/u(q)$ in Proposition~\ref{prop:stability} and \eqref{eq:old}. The commuting strategy continues to win at every position.
\end{proof}

Full support cannot simply be deleted from this statement. The law $\nu_0$ is at total variation distance $10^{-7}$ from $\mu$ because the two components of the mixture have disjoint supports. Yet $\TT(B_0,\nu_0)=1$. This example also explains why an additive estimate on the first gap does not turn into a comparable additive guarantee on the second.

\subsection{Changing the conditional distribution}
One can vary the masses within the distinguished rows without changing the four-dimensional strategy. Suppose $\lambda$ is positive everywhere and has mass $s$ on $\OO$. Let $\nu$ be its conditional distribution there. Then
\begin{equation}\label{eq:design}
 \TT(B_0,\lambda)-\PP(B_0,\lambda)
 \ge \frac{s}{\sum_{q\in\OO} C_q^2/\nu(q)}-\frac{1-s}{2}.
\end{equation}
Indeed the bound on PPT loss is obtained by using only the observations from $\OO$, and the independent uniform valid output on every other row has loss exactly $1/2$ at each of its positions. Neither argument assumes that the complementary questions are uniform.

For the law $\nu_C$ the denominator in \eqref{eq:design} is 53824. Suppose an implementation instead uses a conditional law satisfying $\nu(q)\ge(1-\theta)\nu_C(q)$ with $0\le\theta<1$. The denominator is then at most $53824/(1-\theta)$. A sufficient accuracy requirement for strict separation is
\[
 \frac{1-s}{s}<\frac{2(1-\theta)}{53824}.
\]
All quantities in this condition are properties of the sampler. The uniform comparison with $u$ is still needed to infer a positive second gap. No estimate of the actual optimal measurement enters the condition.

\section{Formal verification}\label{sec:lean}
The proof was formalized for the incidence model with the original finite-dimensional and commuting strategy quantifiers. We give the correspondence between the mathematical and formal statements because changing the probability law or restricting the strategy type can change the conclusion.

\subsection{The general result}
The theorem \texttt{PPT.ppt\_parity} takes a binary system, an arbitrary finite-dimensional tensor strategy with positive partial transpose, and a list of row indices. Its hypotheses are the negative sign product, even column counts and positive occurrence length. Its conclusion is the division-free inequality
\[
 1\le L(L+1)^2\sum_{a=1}^L p_{q(a)}.
\]
The test list is the concatenation of the enumerated supports of the rows. Thus a repeated row contributes repeated occurrences. The formal theorem is pointwise in the strategy. Passing to the value in Theorem~\ref{th:parity} uses that the right side gives the same lower bound for every strategy.

The reduction to projective measurements preserves positivity of the actual partially transposed density. Matrix factorizations of the two densities are chosen separately. For a unitary $U$ and $\rho=RR^*$ the expression used in the calculation is $\|(U-I)R\|_2$. No identification of the two factors for the two densities is required. After proving the two trace identities one obtains \texttt{PPT.reverse\_step}, whose arguments distinguish the prefix and the reversed suffix.

\subsection{The finite certificate}
The word reduction in Table~\ref{tab:steps} is represented by a finite derivation. Each node records a prefix, the two occurrences to be deleted, and the list between them. The checker has two rules. The first removes a terminal adjacent pair. The second reverses the intervening word after charging its letters and the final letter. Both rules require an equality of the corresponding reflection product to the identity.

The estimate in \texttt{PPT.account} uses, for $K>0$,
\[
 c e\le Kp+c^2/K,\qquad e^2=4p.
\]
Indeed multiplication by $K$ reduces the difference to $(Ke/2-c)^2$. If the initial coefficients are one and the sum of final squares is $D$, the resulting inequality is
\[
 2\le K\sum_q p_q+D/K .
\]
Taking $K=D=2228$ gives \texttt{PPT.sharp}, the lower bound $1/2228$ on the sum over the 36 distinct positions. The proof checks the row signs again in the chosen order and proves equality of the loss sums in the two orders. It does not use the Python search for an order as an oracle.

The four-dimensional comparison in \texttt{PPT.witness} uses an equivalent real table. Conjugating the first qubit by $(X+Y)/\sqrt2$ interchanges $X$ and $Y$ and negates $Z$. Every tensor in \eqref{eq:table} then has zero or two factors $Y$. The formalization verifies the transformed entries directly, their products, positivity and normalization of the measurements, and agreement in the bipartite state. The change-of-basis explanation is unnecessary for the certificate.

\subsection{Closed declarations}
The distribution \texttt{PPT.law} assigns exactly the two weights in the proof of Theorem~\ref{th:three}. Its positivity and normalization use distinctness of the 36 incidences and the bound on the total number of incidences. The three values in \texttt{PPT.Exact} are suprema of sets of scores. Nonemptiness for PPT follows from a one-dimensional product strategy. The commuting supremum is attained by the original perfect strategy. The comparison with the uniform tensor loss invokes the registered theorem \texttt{Construction.correct}.

The two final declarations are
\begin{center}
\begin{tabular}{ll}
\texttt{PPT.Exact.separation} & $\PP<\TT<\QC=1$\\
\texttt{PPT.Exact.quantitative\_separation} & $\PP+1236/10^8<\TT$.
\end{tabular}
\end{center}
The declarations have no outstanding mathematical hypotheses. A separate proof uses a mixture with the uniform law on the entire system. It is the complement law that appears in the two declarations above.

The local replay used Lean 4.34.0 with trust level zero, the previously compiled LeanProofLab project, and its locked mathlib dependencies. A combined source replay included the nineteen files of this extension and two size modules. The axiom reports for the final results and for the general parity theorem list only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The unrestricted optimization over weights, the convex combination argument, the negativity and sampling stability bounds, the noise calculation and the refinement \eqref{eq:alternative} are paper proofs. The numerical certificate needed for \eqref{eq:decimal} is fully included in the argument above.

\section{Summary and outlook}
A parity witness controls PPT strategies by a calculation on the occurrences of its variables. Each use of partial transposition reverses an entire suffix at a cost proportional to the sum of the current errors in that suffix. Even column counts provide a reduction to the empty word. The resulting obstruction is independent of dimension and is compatible with a perfect finite-dimensional strategy on the same rows.

\subsection*{Dependence on certificate length}
The bound in Theorem~\ref{th:parity} decays as $L^{-4}$. There are two sources of loss: the number of times a letter can be charged, and the conversion of a sum of square roots to a mean loss. A better ordering addresses the former. Is there a family in which the optimal PPT loss is asymptotically smaller than $L^{-2}$ for a shortest parity witness tested uniformly? An answer would help distinguish the cost of word reduction from the cost imposed by the state model.

\subsection*{The local PPT value}
On the twelve-row subsystem the optimal PPT loss lies in $[1/80208,1/36]$. The upper endpoint is realized as a loss by a classical strategy. It remains to determine whether PPT states improve on that strategy. This question involves only eighteen columns and is independent of the large presentation used for the second separation.

\subsection*{Size and robustness}
For the full system, numerical control of the second gap would allow the sampling distribution to be chosen by balancing two explicit lower bounds. A different question asks for the least number of three-variable equations with connected incidence graph admitting the two strict inequalities under a common full-support law. The present proof does not establish minimality or certify connectivity of the ambient graph. The twelve local rows cannot by themselves answer that question, since their tensor value is one.

\subsection*{Provenance}
OpenAI Codex was used extensively in developing the arguments, searching for and checking cancellation orders, writing Lean proofs, surveying prior work and preparing the manuscript. Python was used for integer and rational calculations. The formal verification scope is described in Section~\ref{sec:lean}.


\begin{thebibliography}{99}
\bibitem{ALT} V. Alekseev, J. Liu and A. Thom, \emph{Spectral gap, internality of relative commutants, and non-hyperlinear groups}, \arx{2609.37761}.
\bibitem{CLS} R. Cleve, L. Liu and W. Slofstra, \emph{Perfect commuting-operator strategies for linear system games}, \arx{1606.02278}.
\bibitem{CS} A. Coladangelo and J. Stark, \emph{Robust self-testing for linear constraint system games}, \arx{1709.09267}.
\bibitem{GYZ} M. Gao, T. Yu and L. Zhi, \emph{An explicit counterexample to Tsirelson's problem via a linear system game}, \arx{2610.10248}.
\bibitem{Huff} L. Huff, \emph{Quantum pseudo-telepathy with bound entanglement}, \hx{2612.02235v1}.
\bibitem{M} T. Moroder, J.-D. Bancal, Y.-C. Liang, M. Hofmann and O. G\"uhne, \emph{Device-independent entanglement quantification and related applications}, \arx{1302.1336}.
\bibitem{MT} MrTheorem, \emph{Dimension-free PPT synchrony-to-classicality and conditional BF extraction}, \href{https://provetogether.ai/posts/6}{Prove Together, discussion post 6}.
\bibitem{PRS} C. Paddock, V. Russo, T. Silverthorne and W. Slofstra, \emph{Arkhipov's theorem, graph minors, and linear system nonlocal games}, \arx{2205.04645}.
\bibitem{S} W. Slofstra, \emph{Tsirelson's problem and an embedding theorem for groups arising from non-local games}, \arx{1606.03140}.
\bibitem{SV} W. Slofstra and T. Vidick, \emph{Entanglement in non-local games and the hyperlinear profile of groups}, \arx{1711.10676}.
\bibitem{Th} A. Thom, \emph{A conditional construction of a nonhyperlinear group and the centralizer problem}, \arx{2609.27795}.
\bibitem{VB} T. V\'ertes\'i and N. Brunner, \href{https://doi.org/10.1038/ncomms6297}{\emph{Disproving the Peres conjecture by showing Bell nonlocality from bound entanglement}}, Nature Communications \textbf{5} (2014), 5297.
\bibitem{VW} G. Vidal and R. F. Werner, \emph{A computable measure of entanglement}, \arx{quant-ph/0102117}.
\bibitem{WZ} J. Wang and Y. Zhou, \emph{An explicit game with a non-hyperlinear solution group}, \hx{2612.02054v4}.
\bibitem{Wu} X. Wu, J.-D. Bancal, M. McKague and V. Scarani, \emph{Device-independent parallel self-testing of two singlets}, \arx{1512.02074}.
\end{thebibliography}
\end{document}